\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Circumference bounds for 3-connected claw-free graphs with small minimum degree},
  pdfsubject={Minimum degree four with order at least 41; degrees five to seven; degree-three exceptions}}
\usepackage{enumitem}
\setlist{itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\av}{\operatorname{av}}
\newcommand{\Ep}{\mathcal E}
\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\numberwithin{equation}{section}
\title{Circumference bounds for 3-connected claw-free graphs\protect\\with small minimum degree}
\author{}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $H$ be a 3-connected claw-free graph of order $n$, minimum degree
$\delta$, and circumference $c(H)$. We prove
$c(H)\ge\min\{n,9\delta-3\}$ when $\delta\in\{5,6,7\}$, and also
when $\delta=4$ and $n\ge41$. We characterize all 3-connected
claw-free graphs with $c(H)<\min\{n,21\}$ by four explicit families obtained from the Petersen graph. Consequently, outside these exceptions,
$c(H)\ge\min\{n,9\delta-6\}$ holds for $\delta=3$.
The proofs use claw-free closure, Catlin reduction, and closed trails
through twelve prescribed vertices. A weighted selection lemma and
an averaging argument give the degree-four result without a computer
search. The bounds are sharp for minimum degrees three, five, six and seven.
\end{abstract}


\section*{Introduction}
All graphs in this paper are finite. Graphs are simple unless parallel
edges are explicitly allowed. The order, minimum degree and circumference
of a graph $H$ are denoted by $n$, $\delta(H)$ and $c(H)$, respectively.
Thus $c(H)$ is the length of a longest cycle, and $H$ is Hamiltonian
when $c(H)=n$. A graph is claw-free if it has no induced $K_{1,3}$.
We study lower bounds on the circumference of a 3-connected claw-free
graph in terms of its minimum degree.

Dirac~\cite{Dirac} proved that every 2-connected graph satisfies
$c(H)\ge\min\{n,2\delta(H)\}$. For 2-connected claw-free graphs,
Matthews and Sumner~\cite{MS} improved this to
$c(H)\ge\min\{n,2\delta(H)+4\}$. For 3-connected claw-free graphs, Li established the bounds
$\min\{n,4\delta(H)\}$ (see~\cite{Li2000}) and
$\min\{n,5\delta(H)-5\}$~\cite{LiThesis}.
Li and Xiong~\cite{LX2005} proved the bound $\min\{n,6\delta(H)-17\}$.
Li, Cui, Xiong, Tian, Jiang and Yuan~\cite{Li2009} subsequently proved
$c(H)\ge\min\{n,6\delta(H)-15\}$. They also proposed
\cite[Conjecture 1.8]{Li2009} that every 3-connected claw-free graph
satisfies $c(H)\ge\min\{n,9\delta(H)-6\}$.

Chen~\cite{Chen2016} studied the stronger bound
$\min\{n,9\delta(H)-3\}$ and proved it for $\delta(H)\ge8$.
The Petersen construction discussed in those papers has order
$10d-5$, minimum degree $d$, and circumference $9d-3$.
We describe it in Proposition~\ref{prop:sharp}.

Further improvements are possible after excluding specified Petersen
constructions. Chen~\cite{Chen2017} described five families with this
property. For $\delta\ge16$, excluding successively the first one,
two, three and four families yields the bounds
$\min\{n,10\delta-3\}$, $\min\{n,11\delta-7\}$,
$\min\{n,11\delta-3\}$ and $\min\{n,12\delta-10\}$,
respectively. For $\delta\ge23$, excluding all five yields
$\min\{n,12\delta-7\}$. Here the closure is obtained by successively completing connected
vertex neighbourhoods, as recalled in Section~\ref{sec:high}.
The families are defined by the contraction structure of the
triangle-free graphs whose line graphs are these closures; their definitions and the corresponding classifications
appear in~\cite{Chen2017}. That paper also settles Li's conjecture
on the bound $\min\{n,10d-4\}$ for 3-connected $d$-regular claw-free
graphs. More recently, Chen~\cite{Chen2024} proved that, for
$\delta(H)\ge15$, a 3-connected claw-free graph has a 2-factor
containing a cycle of length at least $\min\{n,9\delta(H)-3\}$.
Here a 2-factor is a spanning subgraph each of whose components is a
cycle; requiring the long cycle to belong to a 2-factor is an
additional conclusion.

Closely related work concerns degree conditions that force Hamiltonicity.
Li~\cite{Li1993} proved Hamiltonicity when $n\le5\delta(H)-5$.
Favaron and Fraisse~\cite{FF} proved Hamiltonicity under
$\delta(H)\ge(n+38)/10$. Lai, Shao and Zhan~\cite{LSZ}
proved that, for $n\ge196$ and $\delta(H)\ge(n+5)/10$, a
non-Hamiltonian graph must satisfy $\delta(H)=(n+5)/10$ and have
closure equal to the line graph of the Petersen graph with
$(n-15)/10$ pendant edges at each vertex. In particular,
$\delta(H)\ge(n+6)/10$ forces Hamiltonicity in that range.
Li's bound $\delta(H)\ge(n+23)/11$ for $n\ge220$, recorded
in~\cite[Theorem 1.6]{Li2009}, allows a larger explicitly described
Petersen family. Li~\cite{Li2013} later obtained a classification
under $n\ge363$ and $\delta(H)\ge(n+34)/12$.
Chen, Lai and Xiong~\cite{CLX2017} developed a general classification
for a fixed positive integer $p$ and $\epsilon\in\mathbb R$ when
$\delta(H)\ge(n+\epsilon)/p$ and $n$ is sufficiently large:
the exceptional families arise from finitely many graphs of order at
most $\max\{12,3p-5\}$.
Liu, Wang and Zhang~\cite{LWZ2026} proved a related local statement:
in every 3-connected non-Hamiltonian claw-free graph, for each
$1\le k\le9$, some vertex of minimum degree is an end of an induced
path on $k$ vertices. They used this to extend degree conditions for
Hamiltonicity to the ends of induced paths.

The degree bounds above are complemented by bounds in terms of order alone. Bilinski, Jackson, Ma
and Yu~\cite{BJMY} proved $c(H)\ge(n/12)^\beta+2$, where
$\beta\approx0.753$ is the positive solution of
$4^{1/\beta}-3^{1/\beta}=2$. Thus, even when the minimum degree is
fixed, the circumference tends to infinity with the order. The bounds
studied here concern the dependence on the minimum degree at small
values, where the hypotheses of Chen's degree theorem do not apply.

Our first result proves $c(H)\ge\min\{n,9\delta(H)-3\}$ for
$\delta(H)\in\{5,6,7\}$ and for $\delta(H)=4$ with $n\ge41$;
see Theorem~\ref{thm:high}. Together with~\cite{Chen2016}, it
establishes this bound for every $\delta(H)\ge5$.
The constants for minimum degrees five, six and seven are best
possible. 
Minimum degree three has a different conclusion. We characterize
all 3-connected claw-free graphs with $c(H)<\min\{n,21\}$ by four
explicit families; see Definition~\ref{def:exceptions} and
Theorem~\ref{thm:three}. Every exception has minimum degree three,
order twenty or twenty-one, and circumference one less than its order.
These graphs show that the original conjecture needs exceptions at
minimum degree three. After they are excluded, the bound
$\min\{n,9\delta(H)-6\}$ holds and the constant twenty-one is best
possible.

The paper has two sections of proofs. Section~\ref{sec:high} treats
minimum degrees four to seven. We use Ryj\'a\v cek's closure and
Catlin's reduction to count edges dominated by closed trails.
A theorem on twelve prescribed vertices reduces the main argument
to weighted vertex selection or a Petersen contraction. The
degree-four proof also uses the independence bound of Heckman and
Thomas and a selection lemma for weighted triangle-free graphs.
Section~\ref{sec:three} proves the exception classification, including
the step from the closure back to the original graph. Both proofs
are independent of computer enumeration.

\section{Minimum degrees four, five, six and seven}\label{sec:high}

\begin{theorem}\label{thm:high}
Let $H$ be a 3-connected claw-free graph of order $n$ with
$\delta(H)\in\{4,5,6,7\}$. If $\delta(H)=4$, assume additionally
that $n\ge41$. Then
\[
c(H)\ge\min\{n,9\delta(H)-3\}.
\]
For each of $\delta(H)=5,6,7$, the constant $9\delta(H)-3$ is best
possible.
\end{theorem}

We first introduce the notation used in both sections. For a graph $G$,
write $v(G)=|V(G)|$, $e(G)=|E(G)|$ and
$D_i(G)=\{v\in V(G):d_G(v)=i\}$. For $S\subseteq V(G)$,
$G[S]$ is the induced subgraph and $e_G(S)=e(G[S])$.
For disjoint vertex sets $X,Y$, let $e_G(X,Y)$ count the edges with
one end in each set; $d_X(v)$ counts the neighbours of $v$ in $X$.
The independence number $\alpha(G)$ is the largest size of an independent
vertex set. A graph is cubic if all its degrees are three, and subcubic if its
maximum degree is at most three. A graph is nontrivial if it has at
least two vertices. A leaf is a vertex of degree one, and its incident
edge is pendant. Suppressing a degree-two vertex deletes it and
replaces its two incident edges by an edge between its neighbours.

A trail is a walk with no repeated edge. We identify a nontrivial closed
trail with its connected subgraph in which every vertex has even degree,
and also allow a single vertex as a closed trail. A trail dominates an
edge when it contains at least one end of that edge. It is dominating
if it dominates every edge, and spanning if it contains every vertex.
A graph with a spanning closed trail is called supereulerian.
A vertex cover meets every edge. We denote the Petersen graph by $P$.
We use its standard properties: it is cubic, triangle-free and
3-edge-connected; it has no Hamilton cycle, but $P-v$ has a Hamilton
cycle for every vertex $v$. See, for example,~\cite{BM}.

The line graph $L(F)$ has vertex set $E(F)$, with two vertices adjacent
exactly when their edges share an end. A local completion at a vertex
joins all pairs of its neighbours. The closure $\cl H$ of a claw-free
graph is obtained by applying local completions at vertices whose
neighbourhoods are connected and not complete, until none remain.
Ryj\'a\v cek's closure theorem
\cite{Ryjacek} gives a triangle-free simple graph $F$ such that
\[
\cl H=L(F),\qquad c(H)=c(L(F)),\qquad
\sigma:=\min_{uv\in E(F)}(d_F(u)+d_F(v))\ge\delta(H)+2.
\]
Closure does not decrease connectivity. We may assume $\cl H$ is not
complete, since otherwise $H$ is Hamiltonian. The graph $F$ is then
essentially 3-edge-connected: no edge cut of size at most two separates
two subgraphs that both contain edges. Also, $|E(F)|=n$.

Since $\sigma\ge5$, vertices of degree at most two in $F$ are
independent. Delete the leaves of $F$ and suppress its degree-two
vertices. The resulting core $F_0$ is a 3-edge-connected multigraph;
each core edge represents a path of length one or two in $F$.
These facts, including the dominating-trail lifting criterion, are
stated in~\cite[Theorem 2.5]{Chen2016}.

A graph $J$ is collapsible if, for every even-cardinality set
$X\subseteq V(J)$, it has a spanning connected subgraph whose
odd-degree vertex set is exactly $X$. Contract the maximal collapsible
subgraphs of $F_0$ and denote the resulting Catlin reduction by $R$.
Here contraction identifies all vertices in a connected subgraph and
deletes loops; parallel edges are retained. The subgraph identified
with a quotient vertex is its contraction branch. Catlin's theorem
ensures that the maximal collapsible subgraphs partition $V(F_0)$.
A graph is reduced if each maximal collapsible subgraph is a single
vertex.
We use the following standard consequences of the reduction theory
\cite{Catlin,CHL,Chen2016}:
\begin{enumerate}[label=(\roman*)]
\item $R$, unless it is a single vertex, is simple, triangle-free and
3-edge-connected. Every subgraph of a reduced graph is reduced.
\item A connected reduced graph $J\notin\{K_1,K_2,K_{2,t}:t\ge2\}$
satisfies $e(J)\le2v(J)-5$.
\item If $R$ is supereulerian, then $H$ is Hamiltonian. If it is not
supereulerian and $R\ne P$, then $|D_3(R)|\ge12$.
\end{enumerate}
The last statement is~\cite[Lemma 5.1]{CCFan}; see also
\cite[Theorem 2.4(d)]{Chen2016}.

We shall also use the following theorem in its prescribed-vertex form.
\begin{theorem}[Chen--Lai--Li--Li--Mao~\cite{Twelve}]\label{thm:twelve}
Let $G$ be 3-edge-connected and $S\subseteq V(G)$ with $|S|\le12$.
Either $G$ has a closed trail through $S$, or $G$ can be contracted
to $P$ so that each of the ten contraction branches meets $S$.
\end{theorem}

In the remainder of the reduction argument, assume $H$ is not
Hamiltonian. Thus $R$ is nontrivial and not supereulerian.
For $v\in V(R)$, let $U_v$ be the vertices of $F$ of degree at least
three that form the branch contracted to $v$ in $F_0$. Let $w(v)$ be the number of
$F$-edges with an end in $U_v$. Put
\[
A=\{v:|U_v|>1\text{ or some vertex of }U_v
\text{ has a leaf neighbour in }F\}.
\]
Thus $v\notin A$ represents one original vertex without a leaf
neighbour; it may still be adjacent to a degree-two vertex in $F$.
We have
\[
v\notin A\Longrightarrow w(v)=d_R(v),\qquad
v\in A\Longrightarrow w(v)\ge\max\{\sigma-1,d_R(v)+1\}.
\]
Indeed, the neighbour of a leaf has degree at least $\sigma-1$.
Otherwise choose an internal core edge of a nontrivial branch.
If it is unsubdivided, its two ends are incident with at least
$\sigma-1$ distinct original edges. If it was subdivided, both ends
have degree at least $\sigma-2$, and their incident-edge union has
size at least $2\sigma-5\ge\sigma-1$.
The internal edge or a pendant edge also contributes at least one
edge beyond the $d_R(v)$ branch-boundary contributions.

For $S\subseteq V(R)$, define
$f(S)=\sum_{v\in S}w(v)-e_R(S)$. If $S$ lies on a closed trail of $R$, then
\begin{equation}\label{eq:lift}
c(H)\ge f(S).
\end{equation}
To see this, fix a closed trail through $S$ in $R$. At every visited
branch, let $X$ consist of the original core vertices incident with an
odd number of external edges of this trail. The total number of these
external edges is even, so $|X|$ is even. Collapsibility supplies a
spanning connected subgraph of the branch with odd-degree set $X$.
Its union with the external trail edges has even degree at every
vertex. The union over all visited branches is connected. It is
therefore a closed trail, and it visits all core vertices in those
branches. Replacing each suppressed edge used by this trail with its
original path preserves connectedness and even degrees. The lifted trail dominates all edges
incident with the sets $U_v$, $v\in S$. Two such incident-edge sets
overlap only on an unsubdivided edge between the corresponding
branches. There are at most $e_R(S)$ such overlaps. Finally, a trail
dominating $r\ge3$ edges yields a cycle of length at least $r$ in the
line graph, by Harary--Nash-Williams~\cite{HNW} applied to the dominated
edge subgraph.

Call a vertex cover of $R$ \emph{adequate} if it contains $A$ and both
ends of every subdivided edge between branches. A closed trail through
an adequate cover lifts to a dominating closed trail of $F$: internal
branch edges and pendant edges have their branches in $A$, an
unsubdivided edge has a visited end because the set is a vertex cover,
and the two halves of each subdivided edge have visited original ends.
Thus $H$ is Hamiltonian by~\cite{HNW}. For $R\ne P$, write $n_3=|D_3(R)|$ and
$z=\sum_{d_R(v)\ge5}(d_R(v)-4)$.
The reduction bounds give
\begin{equation}\label{eq:n3}
n_3\ge12,\qquad n_3\ge10+z,
\end{equation}
because $2e(R)=4v(R)-n_3+z\le4v(R)-10$.
For any $V_0\subseteq V(R)$ of size $N\ge12$, each vertex belongs to a uniformly chosen twelve-element subset
with probability $12/N$, and both ends of any edge belong to it with
probability $12\cdot11/(N(N-1))$. Consequently,
\begin{equation}\label{eq:average}
\av_{\substack{S\subseteq V_0\\|S|=12}} f(S)
=\frac{12}{N}\sum_{v\in V_0}w(v)
-\frac{132}{N(N-1)}e_R(V_0).
\end{equation}

\begin{lemma}\label{lem:deletion}
Let $J$ have $N\ge12$ vertices with nonnegative integer weights $t(v)$,
and let $\gamma\ge6$. If
\[
e(J)-\sum_vt(v)\le2(N-12)+\gamma,
\]
then some twelve-element set $S$ satisfies
$e_J(S)-\sum_{v\in S}t(v)\le\gamma$.
\end{lemma}
\begin{proof}
While more than twelve vertices remain, delete a vertex with
$d(v)-t(v)\ge2$ whenever possible. Each deletion decreases
$e-\sum t$ by at least two. If twelve vertices remain, the conclusion
follows. If the process stops with more than twelve vertices, all remaining vertices satisfy
$d(v)\le t(v)+1$. For any twelve of them,
$2e(S)\le\sum_{S}t+12$, so $e(S)-\sum_St\le6-\tfrac12\sum_St\le6\le\gamma$.
\end{proof}

\begin{lemma}\label{lem:ports}
If a simple triangle-free 3-edge-connected graph $R$ contracts to $P$,
then every non-singleton contraction branch $J$ has the following
property. For any two of its three boundary edges, there is a trail in
$J$ joining their internal ends, visiting the end of the third boundary
edge, and dominating at least six edges of $J$.
\end{lemma}
\begin{proof}
Take each branch to be induced. It has no bridge: one side of a bridge
would carry at most one of the three external edges, giving an edge cut
of $R$ of size at most two. Thus $J$ is 2-edge-connected.
In a 2-edge-connected graph, for any $x,y,z$, possibly coincident,
there is an $(x,y)$-trail through $z$; see
\cite[Lemma 3.2]{Chen2016}. Choose such a trail $T$ with as many vertices
as possible, where $x,y,z$ are the three boundary ends.

First $|V(T)|\ge4$. For $x=y$ a nontrivial closed trail contains a cycle
and the assertion follows from triangle-freeness; a trivial trail can
be replaced by a cycle through its vertex. If $x\ne y$ and $T$ has at
most three vertices, it is a path of length at most two. Since a nontrivial
2-edge-connected triangle-free graph has at least four vertices,
$J-V(T)$ is nonempty. A component
of $J-V(T)$ sends at least three edges to $T$, since all boundary ends
belong to $T$. If two attachment edges have the same end on $T$, a path in the
component between their other ends, together with these edges, is a
closed trail meeting $T$ only at that end. Insert it into $T$.
Otherwise the three vertices of $T$ each have an attachment, and two
consecutive vertices can be joined through the component. Replace
their path edge by this path. In both cases no edge is repeated,
the ends and all old vertices of $T$ are retained, and a new vertex
is visited. This contradicts the choice of $T$.

If $T$ has at least five vertices, choose five of them. Mantel's theorem~\cite{BM} bounds their induced
graph by six edges, so they are incident with at least
$15-6-3=6$ internal edges of $J$. If $T$ has four vertices and their
induced graph has at most three edges, the same count is $12-3-3=6$.
Otherwise these four vertices induce a $C_4$. They cannot be all of
$J$, since $8+3<12$. The remaining vertices send at least three edges
to the four vertices, which therefore dominate at least $4+3=7$
internal edges. This proves the lemma.
\end{proof}

If a Petersen contraction has every branch meeting
$U=A\cup\{v:d_R(v)\ge4\}$, a singleton branch must belong to $A$:
its degree in $R$ is three. Its internal original-edge contribution is
$w(v)-3\ge\sigma-4$, whereas Lemma~\ref{lem:ports} supplies six
internal contributions in a non-singleton branch. Lift a nine-cycle
of $P$, using in each branch a trail through all three boundary ends.
The nine-cycle meets at least one end of each of the fifteen
Petersen edges. Each such end is visited in its branch, including
the ends of boundary edges not used by the cycle. Hence each quotient
edge contributes at least one dominated original edge, even if its
original path was subdivided. These fifteen edges are distinct and
are separate from the internal contributions.
Consequently these contractions give, respectively,
\begin{equation}\label{eq:petersen-high}
c(H)\ge42\quad(\sigma\ge7),\qquad
c(H)\ge51\quad(\sigma\ge8),\qquad
c(H)\ge60\quad(\sigma\ge9).
\end{equation}
Only the fixed internal lower bounds $3,4,5$ are used here.
If $R=P$ and a vertex is outside $A$, it has original degree three,
no leaf neighbour and, when $\sigma\ge6$, no degree-two neighbour.
Lifting the nine-cycle omitting it dominates all of $F$. If all vertices
belong to $A$, the same count as above applies.

\begin{proof}[Proof of Theorem~\ref{thm:high} for $\delta=5$]
We prove the stronger fixed statement $c(H)\ge\min\{n,42\}$ whenever
$\delta(H)\ge5$. Thus $\sigma\ge7$. Let
$Q=A\cup\{v:d_R(v)\ge4\}$ and $M=|Q|$.
Every vertex outside $Q$ has degree three and lies outside $A$. It has no
degree-two neighbour in $F$, and two such vertices cannot be adjacent
because $3+3<\sigma$. Hence $Q$ is an adequate cover.
The Petersen alternatives were handled in~\eqref{eq:petersen-high}.
Otherwise every set of at most twelve vertices of $Q$ lies on a closed
trail. If $M\le12$, $H$ is Hamiltonian, so assume $M\ge13$.

Let $x=|A\cap D_3(R)|$, $t(v)=w(v)-4$ on $Q$, and $T=\sum_Qt$.
Then $t\ge0$. For a vertex of degree three in $A$, the bound
$w(v)\ge6$ yields $t(v)\ge2$; for a vertex of degree at least five,
$t(v)\ge d_R(v)-4$. These are disjoint groups, so $T\ge2x+z$. Since $R-Q$ consists of $n_3-x$
independent cubic vertices,
\[
2e_R(Q)=4M-x+z-3(n_3-x).
\]
It follows from~\eqref{eq:n3} that
\[
e_R(Q)-T
=2M+x+\frac z2-\frac32 n_3-T
\le2M-18-x-\frac z2\le2(M-12)+6.
\]
Lemma~\ref{lem:deletion}, with $\gamma=6$, gives a twelve-element
$S\subseteq Q$ with
$f(S)=48+\sum_St-e_R(S)\ge42$.
Use~\eqref{eq:lift} to finish the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:high} for $\delta=6$]
We prove $c(H)\ge\min\{n,51\}$ under $\delta(H)\ge6$.
Let $U=A\cup\{v:d_R(v)\ge4\}$,
$Q=A\cup\{v\notin A:d_R(v)\ge5\}$, and $B=U-Q$.
Every vertex of $B$ lies outside $A$ and has degree and weight four.
Every vertex outside $U$ has degree three, lies outside $A$, and has all
its neighbours in $Q$, since $3+4<\sigma$. Thus $U$ is adequate.
After~\eqref{eq:petersen-high}, assume that every set of at most twelve
vertices of $U$ is on a closed trail and $|U|\ge13$.
Write $M=|Q|$, $x=|Q\cap D_3(R)|$, $y=|Q\cap D_4(R)|$,
and $W=\sum_Qw$.

If $M\ge12$, let $t(v)=w(v)-5\ge0$ on $Q$ and $T=\sum_Qt$.
The vertices counted by $x$ have weight at least seven, so $T\ge2x$.
Every cubic vertex outside $A$ has all three neighbours in $Q$.
Subtracting their incident edges from the degree sum on $Q$, and then
discarding the edges from $Q$ to $B$, yields
\[
e_R(Q)\le2M+x+\frac z2-\frac32 n_3.
\]
Therefore
\[
e_R(Q)-T\le2M-15+x-z-T\le2(M-12)+9.
\]
Lemma~\ref{lem:deletion} yields a twelve-element set $S\subseteq Q$ with
$f(S)\ge60-9=51$.

Now suppose $M\le11$. Let $l=|B|$ and $r=12-M$; then $l\ge r+1$.
Let $q=e_R(Q,B)$ and
\[
D=2e_R(Q)+q=4M+2x+z-3n_3.
\]
If $Q$ were empty, then $x=0$ and each of the $n_3\ge12$ cubic
vertices would have all its neighbours in the empty set, a contradiction.
Also $B\ne\varnothing$ and $B$ has no neighbours outside $U$.
Thus 3-edge-connectivity gives $q\ge3$, and $D\ge3$.
Since $z\le n_3-10$ and $n_3\ge12$, we have
$z-3n_3\le-34$. Thus $D\le4M+2x-34\le6M-34$.
Together with $D\ge3$, this implies $M\ge7$.
The weight bounds imply $W\ge4M+3x+3y+z$, whence
\[
W-D\ge3n_3+x+3y\ge M+3\max\{12,10+z\}-z\ge M+34.
\]
For the middle inequality, each of the $M-x-y$ vertices of degree
at least five contributes at least one to $z$, so $x+y\ge M-z$.
For the last inequality, $3\max\{12,10+z\}-z\ge34$: when
$z\le2$ it equals $36-z$, and when $z\ge2$ it equals $30+2z$.

For $7\le M\le10$, choose any $r$ vertices $X\subseteq B$ and set
$S=Q\cup X$. Mantel's theorem~\cite{BM} gives $e_R(X)\le\floor{r^2/4}$,
and $e_R(Q)+e_R(Q,X)\le D$. Hence
\[
f(S)\ge W+4r-D-\floor{r^2/4}
\ge46+3r-\floor{r^2/4}\ge51
\]
since the last expression equals $51,53,54,55$ for $r=2,3,4,5$, respectively.
For $M=11$, choose $v\in B$ of minimum degree into $Q$.
As $l\ge2$, $d_Q(v)\le\floor{q/2}$, and
\[
f(Q\cup\{v\})\ge W+4-\floor{D/2}
=(W-D)+4+\ceil{D/2}\ge45+4+2=51.
\]
The required closed trail and~\eqref{eq:lift} finish the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:high} for $\delta=7$]
Assume $\sigma\ge9$. Define
$B=\{v\notin A:d_R(v)\ge6\}$ and $Q=A\cup B$.
Let $C$ be the ends of a maximum matching of $R-Q$, and let
$V_0=Q\cup C$. The unmatched vertices of $R-Q$ are independent, since otherwise
the matching could be enlarged. Hence $V_0$ is a vertex cover
containing $A$. It is adequate: a vertex outside $A$ incident with a
subdivision has degree at least $\sigma-2\ge7$ and lies in $B$.
Moreover, cubic vertices outside $A$ have all neighbours in $Q$; consequently
each vertex of $C$ has degree four or five. The ends of each matching
edge have degree sum at least nine.

Write $a=|A|$, $b=|B|$, $c=|C|$, $N=a+b+c$,
and $a_3=|A\cap D_3(R)|$. A singleton Petersen branch meeting $V_0$
must lie in $A$, so~\eqref{eq:petersen-high} handles that alternative.
Otherwise all twelve-element subsets of $V_0$ lie on closed trails, and
$N\ge13$ in the non-Hamiltonian case. Let $W=\sum_{v\in V_0}w(v)$. The degree sum on $V_0$ is at most
$4N-a_3+z$. The complement is independent and contains all
$n_3-a_3$ cubic vertices outside $A$; subtracting its degree sum
therefore yields
\begin{align}
2e_R(V_0)&\le4N-a_3+z-3(n_3-a_3)
\le4N+2a-34,\label{eq:edge7}\\
W&\ge8a+6b+\tfrac92c
=\tfrac92N+\tfrac72a+\tfrac32b.\label{eq:weight7}
\end{align}
For the first line, $z-3n_3\le-34$ and $a_3\le a$.
For the second, vertices in $A$ have weight at least eight, vertices
in $B$ have weight at least six, and every matched pair in $C$ has
total weight at least nine.
Let $r=a-a_3$ and split $z=z_Q+z_{\rm out}$ according to $Q$.
Each vertex in $B$ contributes at least two to $z_Q$.
Each matched pair has degrees four and five, or five and five, and
therefore contributes at least one to $z_{\rm out}$. Thus
$z_Q\ge2b$ and $z_{\rm out}\ge c/2$.
All edges at cubic vertices outside $A$ end in $Q$.
Consequently $\sum_{v\in Q}d_R(v)-3(n_3-a_3)\ge0$.
Writing out this degree sum and using $n_3\ge10+z$ gives
\[
0\le6a+4b-2r+z_Q-3n_3
\le6a+4b-2r-30-2z_Q-3z_{\rm out}
\le6a-30-\tfrac32c.
\]
Therefore $c\le4a-20$, or $5a+b\ge N+20$.
By~\eqref{eq:average}, \eqref{eq:edge7} and~\eqref{eq:weight7}, the average of $f(S)$ is at least
\[
54+\frac{[42(N-1)-132]a+18(N-1)b-132(2N-17)}{N(N-1)}
\ge54+\frac{42N^2-654N+7740}{5N(N-1)}>59.
\]
The middle inequality uses
$18(N-1)\ge[42(N-1)-132]/5>0$.
The last is equivalent to $17N^2-629N+7740>0$,
whose discriminant is $-130679$.
Some integer $f(S)$ is therefore at least sixty, as required.
\end{proof}

\begin{proposition}\label{prop:sharp}
For every integer $d\ge3$ there is a 3-connected claw-free graph $H_d$
with $(v(H_d),\delta(H_d),c(H_d))=(10d-5,d,9d-3)$.
\end{proposition}
\begin{proof}
Add $d-2$ pendant edges at each vertex of $P$, obtaining $F_d$, and
take $H_d=L(F_d)$. Essential 3-edge-connectivity of $F_d$ gives
3-connectivity of $H_d$. Pendant-edge vertices in the line graph have
degree $d$, and the other vertices have degree $2d$.
A nontrivial closed trail of $F_d$ uses no pendant edge and is a cycle
in its cubic Petersen core. It visits at most nine core vertices and
dominates at most $15+9(d-2)=9d-3$ edges. A Petersen nine-cycle attains
this number. A singleton trail dominates at most $d+1$ edges.
Conversely, any cycle in a line graph corresponds, by~\cite{HNW},
to a closed trail dominating its edge set. This proves the asserted
upper bound as well as the lower bound.
\end{proof}

We turn to minimum degree four. The following selection lemma
will use the order assumption $n\ge41$. For weights
$t(v)$ on a graph $J$, the cost of a set $S$ means $e_J(S)-\sum_{v\in S}t(v)$.

\begin{lemma}\label{lem:weighted3}
Let $J$ be triangle-free on $N\ge12$ vertices with nonnegative
integer weights $t$, and write $L=e(J)-\sum_vt(v)$. If
\[
L\le\min\{3N-41,2N-21\},
\]
then some twelve-element set has cost at most three.
\end{lemma}
\begin{proof}
For a triangle-free graph $K$ of maximum degree at most two, write
$m=v(K)$ and $e=e(K)$. Calculation on path and cycle components gives,
for $0\le k\le m$,
\begin{align}
\min_{|S|=k}e_K(S)&=\max\{0,k-\alpha(K),2k-2m+e\},\label{eq:pathcost}\\
\alpha(K)&\ge\ceil{(3m-e)/5}.\label{eq:pathalpha}
\end{align}
For the lower bounds in the first identity, removing one end of
each edge of $K[S]$ leaves an independent set of size at least
$k-e_K(S)$, while deleting the $m-k$ vertices outside $S$ removes
at most $2(m-k)$ edges. Thus $e_K(S)$ is at least each of the three
displayed quantities.

To attain the bound, choose alternate vertices in each path or cycle
component to form a maximum independent set. A path on $2h$ vertices
has independence number $h$; one further vertex can be added with
one new induced edge, and the remaining $h-1$ additions each create
two. A path on $2h+1$ vertices has independence number $h+1$, and
all $h$ remaining additions create two edges. A cycle on $2h$
vertices has independence number $h$, and each further addition
creates two edges. A cycle on $2h+1$ vertices has independence
number $h$; one addition creates one edge, and each of the remaining
$h$ additions creates two. These choices are obtained by taking
alternate vertices from an end of a path, or from any vertex of a
cycle. The one-edge addition, when present, is made at the end of
the remaining gap. All vertices still to be added then have two
selected neighbours and are pairwise nonadjacent.

There are $2m-e-2\alpha(K)$ one-edge additions in total. When
$k\le\alpha(K)$, take an independent $k$-element set. Otherwise,
start with the maximum independent set, make all available one-edge
additions before any two-edge additions, and stop at size $k$.
This attains the maximum in~\eqref{eq:pathcost}.
For~\eqref{eq:pathalpha}, a path of order $h$ satisfies
$5\ceil{h/2}\ge2h+1=3h-(h-1)$.
An even cycle satisfies $5(h/2)\ge2h$; an odd cycle has $h\ge5$
by triangle-freeness and satisfies $5(h-1)/2\ge2h$.
Adding these inequalities over all components, and using the
integrality of $\alpha(K)$, proves~\eqref{eq:pathalpha}.

Suppose first that $d_J(v)\le t(v)+2$ for all $v$, and write $m=v(J)$.
Whenever a positive-weight vertex has an incident edge, delete that
edge and decrease its weight by one. The inequality $d(v)\le t(v)+2$
is preserved at both ends. The value $L$ is unchanged. For a fixed
vertex set, its cost is unchanged if it contains both ends or excludes
the weighted end, and increases by one if it contains only the
weighted end. Thus any upper bound achieved after these operations
also holds for the same set before them. At the end, all positive weights
are at isolated vertices, and the other vertices induce a graph $K$
of maximum degree at most two. Let there be $j$ positive-weight
isolated vertices, with total weight $\rho\ge j$. If $j\ge12$, twelve of them have negative cost and prove the claim. Otherwise include all $j$, and choose $12-j$ vertices
of $K$ using~\eqref{eq:pathcost}. Since $v(K)=m-j$ and $e(K)=L+\rho$,
some twelve-element set in the original graph has cost at most
\[
\max\{-\rho,12-j-\alpha(K)-\rho,24-2m+L\}.
\]
By~\eqref{eq:pathalpha} and
\[
j+\rho+\ceil{(3m-3j-L-\rho)/5}
=\ceil{(3m-L+2j+4\rho)/5}\ge\ceil{(3m-L)/5},
\]
this is at most
\begin{equation}\label{eq:residualcost}
\max\{0,12-\ceil{(3m-L)/5},24-2m+L\}.
\end{equation}

For a general $J$, repeatedly delete a vertex with $d(v)-t(v)\ge3$
while more than twelve vertices remain. After $r$ deletions the
remaining graph has $m=N-r$ vertices and cost $L'\le L-3r$.
If $m=12$, then $L'\le L-3(N-12)\le-5$, and we are done.
Otherwise the remaining graph has more than twelve vertices and
$d(v)\le t(v)+2$ at every vertex. Moreover,
\[
3m-L'\ge3N-L\ge41,\qquad
24-2m+L'\le24-2N+L-r\le3.
\]
Now~\eqref{eq:residualcost} yields a twelve-element set of cost at most three.
Its cost is the same in the original graph, since deleting vertices
outside it changes neither its induced edges nor its weights.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:high} for $\delta=4$]
Assume $n\ge41$ and, for a contradiction, $c(H)<33$.
In particular $H$ is not Hamiltonian. Use the reduction above with
$\sigma\ge6$, and let $B=\{v\notin A:d_R(v)\ge4\}$, $Q=A\cup B$ and
$\Phi=R-Q$.
Let $I$ be a maximum independent set of $\Phi$, let
$C=V(\Phi)-I$, and let $V_0=Q\cup C$.
Every vertex outside $Q$ has degree three and lies outside $A$. It has no
pendant or degree-two neighbour in $F$, since $\sigma\ge6$.
Consequently $V_0$ is an adequate cover. Also, every vertex of $C$ has a neighbour in $I$, since otherwise it
could be added to the maximum independent set $I$.

Suppose first that $R$ has a Petersen contraction all of whose
branches meet $V_0$. Let $k$ be the number of non-singleton branches
and $h$ the number of singleton branches belonging to $A$.
Every other singleton is cubic and belongs to $C$. Its neighbour in
$I$ must lie in a non-singleton branch, because every branch meets
$V_0$. A Petersen vertex has three neighbours. Two adjacent Petersen
vertices have four neighbours outside the pair, while two nonadjacent
vertices have one common neighbour and hence five neighbours outside
the pair. Hence
\[
k=0\Rightarrow h=10,\qquad k=1\Rightarrow h\ge6,
\qquad k=2\Rightarrow h\ge3.
\]
A non-singleton branch contributes at least six internal edges by
Lemma~\ref{lem:ports}, and an $A$-singleton contributes at least
$w(v)-3\ge2$. Choose nine branches with largest contributions and
lift the corresponding Petersen nine-cycle. The internal contributions
sum to at least eighteen: use $9\cdot2$, $6+6\cdot2$,
$2\cdot6+3\cdot2$, or at least three non-singleton branches,
according as $k=0,1,2$, or $k\ge3$.
Adding the fifteen quotient-edge contributions gives $c(H)\ge33$,
a contradiction. If $R=P$, a vertex outside $A$ can be omitted to
obtain a dominating lifted trail; if every vertex lies in $A$, the
same contribution count gives thirty-three. Thus this case is excluded
as well.

By Theorem~\ref{thm:twelve}, every subset of $V_0$ of size at most
twelve lies on a closed trail. Write $a=|A|$, $b=|B|$,
$c=|C|$, $s=|I|$ and $N=a+b+c$.
If $N\le12$, the adequate cover lies on a closed trail and $H$ is
Hamiltonian. Thus $N\ge13$.
Let $W=\sum_{V_0}w(v)$, $D=\sum_{V_0}d_R(v)$ and $e=e_R(V_0)$.
Since $I$ is independent and all its vertices are cubic,
$2e=D-3s$. We have $D\le W$ and $W\ge5a+4b+3c$.
The independence bound for triangle-free subcubic graphs
\cite{HT} gives
\[
s=\alpha(\Phi)\ge\frac{5(c+s)}{14},\qquad 9s\ge5c.
\]
It follows that $e\le(W-5c/3)/2$. Substituting this in
\eqref{eq:average} gives
\begin{equation}\label{eq:four-average}
\av_{|S|=12} f(S)\ge36-\frac{88}{N-1}
+\frac{(24N-266)a+(12N-188)b}{N(N-1)}.
\end{equation}
Every $f(S)$ is at most $32$, by~\eqref{eq:lift} and our contrary
assumption. For $N\ge24$ the right side of~\eqref{eq:four-average}
is greater than $32$. We next exclude $N=21,22,23$ directly.
In these cases~\eqref{eq:four-average} implies
\[
(24N-266)a+(12N-188)b\le4N(23-N).
\]
The resulting inequalities are $238a+64b\le168$,
$262a+76b\le88$, and $286a+88b\le0$, respectively.
Since $a,b$ are nonnegative integers, each forces $a=0$, and they
give $b\le2,1,0$, respectively; that is, $b\le23-N$.
Every branch now consists of one vertex with no pendant edge, so, with the earlier degree excess $z$,
\[
W=D=3N+b+z,\qquad e=\frac{3N+b+z-3s}{2}.
\]
Also $s\ge13-b$. Indeed, $9s\ge5(N-b)$ implies this whenever
$5N+4b>108$, which covers all cases except $(N,b)=(21,0)$.
In that remaining case $A=B=\varnothing$, so $R$ is cubic and $z=0$.
The integrality of $e=(63-3s)/2$ makes $s$ odd; since $s\ge12$, we
again obtain $s\ge13$.
In the exact average the coefficient of $z$ is positive, and that
of $s$ is positive. After substituting $z\ge0$ and $s\ge13-b$,
the coefficient of $b$ in the numerator is $12N-276\le0$.
We may therefore substitute $b\le23-N$ in that expression to obtain
\begin{align*}
\av f(S)
&=\frac{(12N-78)(3N+b+z)+198s}{N(N-1)}\\
&\ge\frac{(12N-78)(3N+b)+198(13-b)}{N(N-1)}\\
&\ge32+\frac{-8N^2+350N-3774}{N(N-1)}>32.
\end{align*}
The last numerator has values $48,54,44$ for $N=21,22,23$,
respectively. This contradiction proves $13\le N\le20$.

Let $J_0$ be the spanning subgraph of $R[V_0]$ whose edges are the
unsubdivided edges between distinct core branches. Give its vertices
weights $t(v)=w(v)-3\ge0$, and write $T=\sum_{V_0}t(v)$.
Every edge of $F$ is counted by the weights on $V_0$, and it is
counted twice exactly when it is an edge of $J_0$. Therefore
\[
n=W-e(J_0),\qquad L:=e(J_0)-T=3N-n.
\]
Since $n\ge41$ and $N\le20$,
\[
L\le3N-41,\qquad L\le2N-21.
\]
Lemma~\ref{lem:weighted3} supplies a twelve-element set $S\subseteq V_0$
with $e_{J_0}(S)-\sum_St\le3$. Lift a closed trail through $S$.
Counting its dominated edges using the exact overlaps in $J_0$ gives
\[
c(H)\ge\sum_{v\in S}w(v)-e_{J_0}(S)
=36+\sum_St-e_{J_0}(S)\ge33,
\]
our final contradiction. This proves the degree-four case.
\end{proof}

\section{Minimum degree three and the exceptional graphs}\label{sec:three}
We prove a classification stronger than a statement restricted to
minimum degree three. It also specifies exactly what must be excluded.

\begin{definition}\label{def:exceptions}
For $S\subseteq E(P)$ and nonnegative integers $p_v$, let $F(S,p)$
be obtained by subdividing every edge of $S$ once and adding $p_v$
pendant edges at each original vertex $v$ of $P$.
Write $V(S)$ for the set of ends of the edges of $S$. An edge cover
of $V(P)$ means a set of edges incident with every vertex of $P$.
Let $\Ep=\Ep_1\cup\Ep_2\cup\Ep_3\cup\Ep_4$, where each family
consists of the line graphs $L(F(S,p))$ specified below.
\begin{center}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{c >{\raggedright\arraybackslash}p{57mm} >{\raggedright\arraybackslash}p{43mm} rr}
\toprule Family&Subdivision set $S$&Pendant edges&$n$&$c(H)$\\\midrule
$\Ep_1$&A perfect matching&None&20&19\\
$\Ep_2$&A six-edge cover of $V(P)$&None&21&20\\
$\Ep_3$&Five edges satisfying $V(S)\cup\{v\}=V(P)$&One at $v$&21&20\\
$\Ep_4$&A four-edge matching&One at each of the two uncovered vertices&21&20\\\bottomrule
\end{tabular}
\end{center}
\end{definition}

\begin{theorem}\label{thm:three}
For every 3-connected claw-free graph $H$ of order $n$,
\[
c(H)<\min\{n,21\}\quad\Longleftrightarrow\quad H\in\Ep.
\]
Consequently, if $\delta(H)=3$ and $H\notin\Ep$, then
$c(H)\ge\min\{n,9\delta(H)-6\}=\min\{n,21\}$.
\end{theorem}

We first record why no additional exceptions arise when closure edges
are removed.

\begin{lemma}\label{lem:rigidity}
Let $K\in\Ep$ and let $H$ be a spanning claw-free subgraph of $K$
with $\delta(H)\ge3$ and $\cl H=K$. Then $H=K$.
\end{lemma}
\begin{proof}
Write $K=L(F(S,p))$. The original Petersen vertices in $F$ have
degrees three or four. The degree-four vertices are exactly those
with a pendant edge, and there are at most two of them.
Every edge incident with a degree-three vertex of $K$ must remain in
$H$, because $\delta(H)\ge3$.

Consider the clique $K_3$ corresponding to an original degree-three
vertex of $F$. This vertex is incident with a subdivided edge,
since otherwise the covering condition in Definition~\ref{def:exceptions}
would fail. The clique contains a degree-three line-graph vertex $x$,
whose other neighbours are the two clique vertices $y,z$ and a vertex
$t$ for the other half of that subdivision. The edges $xy,xz,xt$
all remain. Triangle-freeness of $F$ says that $t$ is nonadjacent to
$y,z$. Deleting $yz$ would induce a claw at $x$. Therefore the entire
$K_3$ remains.

Each clique $K_2$ corresponding to a subdivision vertex also contains
a degree-three line-graph vertex, so its edge remains. Indeed, a
subdivided edge cannot have two original degree-four ends in these
families: there is at most one degree-four vertex in $\Ep_3$, and
both degree-four vertices of $\Ep_4$ are uncovered by $S$.

Only cliques $K_4$ at original degree-four vertices remain to consider.
Let $\ell$ be the line-graph vertex of the pendant edge and let $Q$
be the other three clique vertices. The three edges from $\ell$ to
$Q$ remain, since $d_K(\ell)=3$. For each $a\in Q$ an external
neighbour $t_a$ remains: use a preserved $K_3$ or $K_2$ at the other
end of the original edge, or the pendant-edge vertex at that end if
it also has degree four. Triangle-freeness gives
$t_a\not\sim Q-\{a\}$.
If $H[Q]$ is a path on three vertices, its middle vertex together with its two ends and
$t_a$ induces a claw. If $H[Q]$ is edgeless, a claw is centred at
$\ell$. Hence
\[
H[Q]\in\{K_3,K_2\cup K_1\}.
\]
In either case the neighbourhood of $\ell$ is complete or disconnected.
For every non-pendant edge vertex, its neighbours at the two ends of
the original edge form two nonempty parts with no edges between them.
Each part is a clique: this is already proved for degrees two and
three; in a $K_4$ part, the same assertion follows from the two
displayed possibilities for $H[Q]$.
Thus no vertex has a connected noncomplete neighbourhood. No local
closure operation can be performed, so $H=\cl H=K$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:three}]
Assume first that $c(H)<\min\{n,21\}$. In particular, $H$ is not
Hamiltonian.
Use the closure and core notation of Section~\ref{sec:high}. Three-connectivity
gives $\sigma\ge5$, and the lifting estimate~\eqref{eq:lift} applies.
For this section only the bounds
\begin{equation}\label{eq:threeweight}
w(v)\ge d_R(v),\qquad w(v)\ge d_R(v)+1\quad(v\in A)
\end{equation}
are needed. If an edge of $R[S]$ was subdivided in $F$, the count
$f(S)$ can be increased by one: its two incident half-edges are
different original edges, so subtracting an overlap for it was unnecessary.

Suppose first that $R\ne P$ but contracts to $P$.
There is a non-singleton branch $J$. Choose a nine-cycle of $P$
passing through its image. In each visited branch join the two chosen
boundary ends by a trail through the third; in $J$ use
Lemma~\ref{lem:ports}. After lifting through the Catlin branches and
restoring subdivided paths, the fifteen quotient edges contribute
at least fifteen dominated original edges. The branch $J$ contributes
at least six additional internal edges. Hence $c(H)\ge21$.

Next suppose $R$ does not contract to $P$, and write $N=v(R)$,
$m=e(R)$. Every set of at most twelve vertices is on a closed trail.
If $N\le12$, this is a spanning trail and $H$ is Hamiltonian.
For $N\ge14$, average over all twelve-element subsets, using
$\sum_vw(v)\ge2m$ and $m\ge3N/2$:
\[
\av f(S)\ge\frac{24m}{N}-\frac{132m}{N(N-1)}
\ge36-\frac{198}{N-1}\ge\frac{270}{13}>20.
\]
Thus $c(H)\ge21$.

For $N=13$, $m\ge20$. For every $u$, the set $S=V(R)-\{u\}$
is a cover on a closed trail, and
\[
\sum_{v\in S}d_R(v)-e_R(S)=m.
\]
If $m\ge21$ this suffices. If $m=20$ and $A\ne\varnothing$,
choose $u$ distinct from a vertex of $A$ and use~\eqref{eq:threeweight}
to gain one edge. If $A=\varnothing$ but some core edge $ab$ is
subdivided, choose $u\notin\{a,b\}$ and use the improved overlap
count to gain one. In the remaining case $F=R$ has twenty edges and
the trail through $S$ dominates every edge; hence $H$ is Hamiltonian.
We have reduced every possible exception to $R=P$.

Suppose $R=P$. For each $v\in V(P)$ let $a_v$ count the original edges
internal to its core branch, including internal subdivisions, together
with all pendant edges attached to that branch. Edges on paths between
different branches are not included. Let $S$ be the set of subdivided
edges between branches, and write
\[
s=|S|,\quad A_0=\sum_v a_v,\quad q=s+A_0,\quad r_v=a_v+d_S(v).
\]
The paths between branches contain $15+s$ edges, and the remaining
edges are counted by $A_0$. Thus $n=15+s+A_0=15+q$.
Lift a nine-cycle omitting $v$. All edges are dominated except possibly
the $a_v$ internal or pendant edges and the half-edge at $v$ on each
of the $d_S(v)$ subdivided incident edges. Consequently $c(H)\ge n-r_v$ for every $v\in V(P)$.
If some $r_v=0$, $H$ is Hamiltonian.
Otherwise all $r_v\ge1$ and
$\sum_vr_v=A_0+2s\le2q$, so $\min_vr_v\le\floor{q/5}$.
For $q\ge7$, this gives
\[
c(H)\ge15+q-\floor{q/5}\ge21.
\]
We are left with $q\le6$ and $r_v\ge1$ for all $v$.

Every non-singleton collapsible core branch has a nontrivial spanning
closed trail. Restoring its internal paths produces a closed trail containing a cycle in the
simple triangle-free graph $F$, hence at least four original internal
edges. Thus a non-singleton branch would imply $A_0\ge4$ and
\[
10\le\sum_vr_v=A_0+2s=2q-A_0\le8,
\]
a contradiction. All core branches are therefore singletons, and
$a_v=p_v$ counts pendant edges. Write $p=\sum p_v$. The inequalities $s+p\le6$ and $2s+p\ge10$
imply $4\le s\le6$. If $s=4$ they force $p=2$; if $s=5$ they
allow $p=0,1$; and if $s=6$ they force $p=0$. Hence the possible
pairs are exactly
\[
(s,p)=(5,0),(6,0),(5,1),(4,2).
\]
When $(s,p)=(5,0)$, all ten endpoints must be distinct, so $S$ is a
perfect matching. When $(s,p)=(6,0)$, $S$ must cover every vertex.
When $(s,p)=(5,1)$, the five subdivision edges and the pendant vertex
must cover every original vertex. When $(s,p)=(4,2)$, equality in the
coverage count forces four disjoint edges and one pendant at each of
the two uncovered vertices. These are precisely the four families in
Definition~\ref{def:exceptions}.
We have proved that $\cl H\in\Ep$. Since $H$ is a spanning
claw-free subgraph of its closure and $\delta(H)\ge3$,
Lemma~\ref{lem:rigidity} now implies $H=\cl H\in\Ep$.

For the converse, consider any graph in $\Ep$ and its defining root
$F(S,p)$. The root is simple and triangle-free. Deleting at most two of its edges breaks at most two
Petersen edge paths. Since $P$ is 3-edge-connected, all ten original
vertices remain in one component. Every other component is at most
an isolated subdivision vertex or leaf. Thus $F(S,p)$ is essentially
3-edge-connected and its line graph is 3-connected and claw-free.
Each family contains an edge with end degrees two and three in its
root, and all root edge-degree sums are at least five. Its line graph
has minimum degree exactly three.

For every listed graph, $r_v=d_S(v)+p_v\ge1$ and $\min_vr_v=1$.
The latter follows also from $\sum_vr_v=2s+p\le12<20$.
Lifting a nine-cycle that omits a vertex with $r_v=1$ dominates
$n-1$ edges, so the circumference is at least $n-1$.
Conversely, a nontrivial closed trail of the root uses no pendant
edge; after suppressing subdivisions it is a cycle in the cubic
Petersen graph and misses an original vertex $v$. The pendant edges
at $v$ and the half-edges at $v$ on incident subdivided paths are
undominated, so at least $r_v\ge1$ edges are missed.
A singleton trail dominates at most four edges, fewer than $n$.
There is no dominating closed trail, and~\cite{HNW} excludes a
Hamilton cycle in the line graph. The circumference is exactly
$n-1$, giving $19$ for $\Ep_1$ and $20$ for the other families.
\end{proof}

\begin{proposition}
The constant $21$ in Theorem~\ref{thm:three} cannot be increased, even
after the four exceptional families are removed.
\end{proposition}
\begin{proof}
Take a perfect matching of $P$ and two additional edges, and subdivide
these seven edges once. Let $F$ be the resulting graph and $H=L(F)$.
Then $H$ is 3-connected and claw-free, $n=22$ and $\delta(H)=3$.
Every original vertex is incident with a subdivision, so every
nontrivial closed trail misses at least one original edge in the
domination count. Hence $H$ is not Hamiltonian.
The total subdivision incidence is fourteen on ten vertices, all
positive, so some original vertex has incidence one. The nine-cycle
omitting it dominates twenty-one edges. Thus $c(H)=21$ and $H\notin\Ep$.
\end{proof}

\end{document}